\documentclass{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hyphens]{url}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\cD}{\mathcal D}
\newcommand{\dd}{\,d}
\DeclareMathOperator{\dv}{div}
\allowdisplaybreaks
\title{The Kuramoto--Sivashinsky Equation on Logarithmically Thin Rectangles\thanks{This paper is entirely AI-generated, so the exposition may be quite poor. The proofs are due to GPT-6.3 Astra, and the text was written by Claude Opus 5.6. The depositor did not write it, but is sharing it in the hope that the results will be of use to others. The paper is formalised in Lean \cite{Lean}, with no assumptions. The Lean statements assert that a global solution exists; its uniqueness, which is standard and is recalled in Section~\ref{local}, is not part of them.}}
\author{Anonymous}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We consider the two-dimensional Kuramoto--Sivashinsky equation $u_t+\Delta^2u+\Delta u+\frac12\nabla|u|^2=0$ for mean-zero gradient fields on a periodic rectangle of length $L\geq1$ and width $h\leq L$. Global existence for large data is open in two dimensions, but it is known on thin rectangles: Kukavica and Massatt proved it for $h\leq cL^{-3/5}$ and $\lVert u_0\rVert_{L^2}\leq ch^{-2}$, after earlier results with larger exponents. We show that $3/5$ can be replaced by any positive number. More precisely, there is an absolute constant $d>0$ such that the solution is global whenever $h^2(1+\log(L/h))\leq d$ and $h^2\lVert u_0\rVert_{L^2}\leq d$. The main step compares the primitive of the vertically averaged velocity with the Hopf--Lax formula for the Hamilton--Jacobi equation, up to a logarithmic error. If the theorem failed, this comparison would produce a nonzero bounded ancient solution of the Burgers equation with fourth-order viscosity whose primitive grows at most logarithmically, and we show that there is none.
\end{abstract}

\setcounter{tocdepth}{1}\tableofcontents

\section{Introduction}
The Kuramoto--Sivashinsky equation \cite{KT,Siv} is a model for unstable flame fronts, among other things. In two space dimensions, and written for the gradient $u=\nabla\varphi$ of the height of the front, it reads
\begin{equation}\label{KS}
 u_t+\Delta^2u+\Delta u+\tfrac12\nabla|u|^2=0 .
\end{equation}
The term $\Delta u$ makes long waves grow, the term $\Delta^2u$ damps short ones, and the nonlinearity moves energy between them. In one dimension the nonlinearity $uu_x$ drops out of the $L^2$ balance, so solutions are global, and a long line of work, including \cite{GO,O,GJO}, describes how large they can be. In two dimensions this cancellation is lost. Whether solutions with large data are global is a well-known open problem.

On the periodic rectangle $[0,L]\times[0,h]$ the equation becomes more tractable when the width $h$ is small, because the part of $u$ that varies in the vertical direction is then strongly damped, and what remains is close to a one-dimensional problem. Sell and Taboada \cite{ST} used this to prove the first global existence theorem on thin rectangles. Their condition was relaxed by Molinet \cite{M} to $h\leq cL^{-67/35}$, by Benachour, Kukavica, Rusin and Ziane \cite{BKRZ} to $h\leq cL^{-22/25}$, and by Kukavica and Massatt \cite{KM} to $h\leq cL^{-3/5}$. The last two results allow all initial data with $\nm{u_0}_{L^2}\leq ch^{-2}$. (We quote the exponents from \cite{KM}.) For small data, global existence is also known on rectangles that need not be thin, if there is no unstable mode \cite{AM1} or only one in each direction \cite{AM2}.

We show that for data of the same size no power of $L$ is needed. The width only has to be small compared with the inverse square root of a logarithm.

\begin{theorem}\label{log}
There is an absolute constant $d\in(0,1]$ with the following property. Let $L\geq1$ and $0<h\leq L$, and let $u_0$ be a mean-zero, curl-free vector field in $L^2$ on the torus with periods $L$ and $h$. If
\begin{equation}\label{cond}
 h^2\bigl(1+\log(L/h)\bigr)\leq d\qquad\text{and}\qquad h^2\nm{u_0}_{L^2}\leq d,
\end{equation}
then \eqref{KS} has a global solution with $u(0)=u_0$.
\end{theorem}

Here a global solution is a continuous function $u:[0,\infty)\to L^2$ that is smooth and satisfies \eqref{KS} for $t>0$. It is unique among mild solutions in $C([0,\infty),L^2)$. The norm is taken with respect to Lebesgue measure, without dividing by the area. The condition in terms of powers follows at once.

\begin{corollary}\label{power}
There is an absolute constant $c_*>0$ such that for every $q>0$, with $\delta=c_*\min(1,\sqrt q)$, the solution is global whenever
\[
 h\leq\delta L^{-q}\qquad\text{and}\qquad\nm{u_0}_{L^2}\leq\delta h^{-2}.
\]
\end{corollary}
\begin{proof}
Take $c_*=d/2$. Then $h\leq\delta\leq d/2\leq1/2$, so $h^2(1+\log(1/h))\leq h\leq d/2$. Since $\sup_{s\geq0}se^{-2qs}=1/(2eq)$,
\[
 h^2\log L\leq\delta^2L^{-2q}\log L\leq\frac{\delta^2}{2eq}\leq\frac{d^2}{8e}\leq\frac d2 .
\]
The sum of the two bounds is the first condition in \eqref{cond}, and the second is clear.
\end{proof}

\paragraph{What is not covered.} The proof is by contradiction and compactness, so it gives no value for $d$. It also gives no bound for the solution that is uniform in time, while \cite{KM} obtains an absorbing ball in $L^2$ under its stronger condition on $h$. A fixed small width with $L\to\infty$ remains open. The factor $\log(L/h)$ in \eqref{cond} is used in one place only, in the summation of a term that comes from the destabilising part $\Delta u$ (see \eqref{osc}).

\paragraph{The idea of the proof.} After rescaling the width to $1$, the coefficient of $\Delta u$ becomes $\nu=h^2$. Let $v(t,x)$ be the vertical average of the horizontal velocity. The rest of the velocity decays exponentially, so $v$ solves the one-dimensional equation $v_t+vv_x+v_{xxxx}+\nu v_{xx}=-f_x$ with a small, rapidly decaying $f$. If the solution is not global, $|v|$ must reach $1$ at some time, and the task is to exclude this.

Let $p$ be the primitive of $v$, so that $p_t+\frac12p_x^2$ equals a sum of small terms and terms with more derivatives. Without them $p$ would be given by the Hopf--Lax formula. Section~\ref{hopf} shows that this formula holds up to an error $C\log(2+T)+C\nu^2T$ over any time span $T$. The upper bound follows by averaging along a moving Gaussian. The lower bound, which is the heart of the paper, follows from an energy estimate for the weight $e^{-\theta g}$, where $g$ is $p$ plus the quadratic cost in the formula. Hopf--Lax solutions are semiconcave, which gives a one-sided bound for the second differences of $p$, and hence, by a dyadic argument, a logarithmic bound for all its oscillations (Section~\ref{limit}).

Suppose now that the theorem fails along a sequence with $d\to0$. Translating to the points where $|v|=1$ and passing to the limit, we find a solution of $v_t+vv_x+v_{xxxx}=0$ for all $t\leq0$, with $|v|\leq1=|v(0,0)|$, whose primitive oscillates at most logarithmically. Local energy estimates show that such a $v$ vanishes at time $0$ (Section~\ref{rigid}), and this is the contradiction.

The use of the Hopf--Lax formula for the one-dimensional equation is not new in itself. A recent paper of Li, Ke, Qiu and Zhang \cite{LKQZ} combines a comparison with the formula and local energy estimates to bound solutions on the line polylogarithmically in time.

\paragraph{Conventions.} $C$ and $c$ are positive constants that may change from line to line. They are absolute unless a dependence is stated. In particular, they never depend on the lengths of the periods, on $\nu$, or on the initial data.

\section{Reduction to one dimension}\label{local}
Put $U(t,x,y)=h^3u(h^4t,hx,hy)$, on the torus with periods $N=L/h\geq1$ and $1$. Then
\begin{equation}\label{scaled}
 U_t+\Delta^2U+\nu\Delta U+\tfrac12\nabla|U|^2=0,\qquad\nu=h^2,\qquad\nm{U(0)}_2=h^2\nm{u_0}_2=:\epsilon .
\end{equation}
We assume $\nu\leq1$ and $\epsilon\leq1$ throughout.

\subsection*{Local theory}
Let $B(t)$ be the semigroup of the linear part. For $0<t\leq1$, $1\leq p\leq r\leq\infty$ and $j\geq0$,
\begin{equation}\label{kernel}
 \nm{\nabla^jB(t)}_{L^p\to L^r}\leq C_jt^{-j/4-(1/p-1/r)/2}.
\end{equation}
Indeed, the kernel on $\R^2$, differentiated $j$ times, is $t^{-(2+j)/4}$ times a Schwartz function of $x/t^{1/4}$ that is bounded uniformly in $\nu$ and $t$, because its symbol in the scaled variable is a monomial times $e^{-|\xi|^4+\nu\sqrt t|\xi|^2}$. Summing over the periods, which are at least $1\geq t^{1/4}$, keeps the $L^1$ bound and the order of the supremum bound, and \eqref{kernel} follows by interpolation of the kernel norms and Young's inequality.

A mild solution is a function $U\in C([0,T],L^2)$ with $U(t)=B(t)U(0)-\frac12\int_0^t\nabla B(t-s)|U(s)|^2\dd s$. Since $\nm{|a|^2-|b|^2}_1\leq(\nm a_2+\nm b_2)\nm{a-b}_2$ and $\nabla B(t):L^1\to L^2$ costs $Ct^{-1/2}$, the right-hand side is a contraction on a ball of $C([0,T],L^2)$ if $T$ is small in terms of $\nm{U(0)}_2$, and mild solutions are unique. Consequently a solution whose $L^2$ norm stays bounded on its interval of existence can be continued. The equation preserves the mean and the curl.

For small $\epsilon$ the solution exists up to time $2$, and
\begin{equation}\label{small}
 \sup_{0\leq t\leq2}\nm{U(t)}_2+\sup_{1/4\leq t\leq2}\nm{U(t)}_\infty\leq C\epsilon,
\end{equation}
where the second bound uses that $\nabla B(t):L^1\to L^\infty$ costs $Ct^{-3/4}$. Finally, if $U$ is bounded by a constant $K$ on a time interval, then at a fixed positive distance from its left endpoint all derivatives of $U$ are bounded in terms of $K$. To gain one derivative, differentiate the product as often as is already controlled and put two derivatives on the kernel, at an integrable cost $Ct^{-1/2}$. Repeating this on finitely many successive subintervals gives all spatial derivatives, and the equation then gives the time derivatives. In particular, solutions are smooth for $t>0$.

\subsection*{The vertical average}
Write $U=(v,0)+W$ with $v(t,x)=\int_0^1U_1\dd y$. Since $U$ is curl-free with mean zero, $\int_0^1U_2\dd y=0$ and $\int_0^Nv\dd x=0$, so $W$ has vertical average zero. Let $Q$ denote the subtraction of the vertical average, and put $f=\frac12\int_0^1|W|^2\dd y$. Since $\frac12|U|^2=\frac12v^2+vW_1+\frac12|W|^2$, the equation splits into
\begin{align}
 v_t+vv_x+v_{xxxx}+\nu v_{xx}&=-f_x,\notag\\
 W_t+\Delta^2W+\nu\Delta W+Q\nabla\bigl(vW_1+\tfrac12|W|^2\bigr)&=0 .\label{W}
\end{align}

\begin{lemma}\label{fluct}
Suppose that $\nm v_\infty\leq1$ and $\nm W_\infty\leq1$ on $[1/2,t_1]$, where $t_1\geq1$, and that \eqref{small} holds. Then for $1\leq t\leq t_1$,
\begin{equation}\label{force}
 \nm{W(t)}_\infty\leq C\epsilon e^{-ct},\qquad\nm{f(t)}_\infty+\nm{f_x(t)}_\infty\leq C\epsilon^2e^{-ct},
\end{equation}
and $v$ and each of its derivatives are bounded by absolute constants.
\end{lemma}
\begin{proof}
Multiply \eqref{W} by $W$ and integrate. The nonlinear term is at most $\frac32\nm W_2\nm{\dv W}_2\leq\frac32\nm W_2\nm{\nabla W}_2$. All frequencies of $W$ have length at least $2\pi$, so this and $\nu\nm{\nabla W}_2^2$ together are at most $\bigl(\frac32(2\pi)^{-3}+(2\pi)^{-2}\bigr)\nm{\Delta W}_2^2\leq\frac12\nm{\Delta W}_2^2$. Hence $\nm{W(t)}_2\leq C\epsilon e^{-ct}$. Using the mild formula for \eqref{W} over the last quarter unit of time, with $\nabla B:L^2\to L^\infty$ at cost $Ct^{-1/2}$, we get the first bound in \eqref{force} for $t\geq3/4$. The same formula with two derivatives on the kernel gives $\nm{\nabla W(t)}_\infty\leq C\epsilon e^{-ct}$ for $t\geq1$. Each product in \eqref{W} has a factor $W$ and $Q$ is bounded on $L^\infty$, so the decay is preserved. This proves \eqref{force}, and the statement on $v$ is the smoothing property above.
\end{proof}

\subsection*{The sequence to be excluded}
Suppose that Theorem~\ref{log} is false. Then there are rectangles and initial data for which the solution of \eqref{scaled} is not global, with
\begin{equation}\label{seq}
 \epsilon\to0,\qquad\nu(1+\log N)\to0 .
\end{equation}
Since $L\geq1$, we have $N\geq h^{-1}=\nu^{-1/2}\to\infty$. For each solution there is a first time after $1/2$ at which $\nm v_\infty$ or $\nm W_\infty$ equals $1$, since otherwise the $L^2$ norm would stay bounded on every bounded time interval. By Lemma~\ref{fluct} it is $\nm v_\infty$ that reaches $1$ if $\epsilon$ is small. These times tend to infinity, because the small-data argument for \eqref{small} can be repeated on any fixed number of unit intervals.

We now move time $1$ to time $0$ and call the first hitting time $t_*$ in the new coordinates. Let $p$ be the periodic function with $p_x=v$, normalised in time such that
\begin{equation}\label{p}
 p_t+\tfrac12v^2+v_{xxx}+\nu v_x=-f .
\end{equation}
On $[0,t_*]$ we have $|v|\leq1$ and $\nm{v(0)}_2\leq C\epsilon$, the force satisfies $0\leq f\leq C\epsilon^2e^{-ct}$ and $|f_x|\leq C\epsilon^2e^{-ct}$, and all derivatives of $v$ and $f$ are bounded by absolute constants. The next two sections use only these facts.

\section{Comparison with the Hopf--Lax formula}\label{hopf}
We regard $p$ and $v$ as periodic functions on the line. For $T>0$, $0\leq a\leq t_*$ and $X\in\R$ put
\[
 m_T=m_T(a,X)=\min_{Y\in\R}\Bigl(p(a,Y)+\frac{(Y-X)^2}{2T}\Bigr).
\]
The minimum is attained since $p(a,\cdot)$ is bounded and continuous. At a minimising point $v(a,Y)=(X-Y)/T$, so $|Y-X|\leq T$.

\begin{proposition}\label{comp}
For $0\leq a<b\leq t_*$, $T=b-a$ and $X\in\R$,
\begin{equation}\label{HL}
 |p(b,X)-m_T(a,X)|\leq C\log(2+T)+C\nu^2T .
\end{equation}
\end{proposition}

\subsection*{The upper bound}
Fix $Y$ and let $\ell(s)$, $a\leq s\leq b$, be the straight line from $Y$ to $X$. Let $G$ be a standard normal variable and $R(s)=(1+\min(s-a,b-s))^{1/3}$. We follow $P(s)=\E\,p(s,\ell(s)+R(s)G)$. Write $\bar v$ and $V$ for the mean and the variance of $v(s,\ell+RG)$. Integrating by parts against the Gaussian density, after subtracting $\bar v$, we find
\[
 \bigl|\E\,\partial_x^jv(s,\ell+RG)\bigr|\leq C_jR^{-j}\sqrt V\quad(j=1,3),\qquad\bigl|\E\,Gv(s,\ell+RG)\bigr|\leq\sqrt V .
\]
By \eqref{p} and $f\geq0$, therefore,
\begin{align*}
 P'&\leq-\tfrac12\bar v^2+\ell'\bar v-\tfrac12V+C\bigl(|R'|+R^{-3}+\nu R^{-1}\bigr)\sqrt V\\
 &\leq\tfrac12|\ell'|^2+C\bigl(|R'|^2+R^{-6}+\nu^2\bigr).
\end{align*}
The functions $|R'|^2$ and $R^{-6}$ have bounded integrals over $[a,b]$, and $\int_a^b\frac12|\ell'|^2=(X-Y)^2/2T$. At the two endpoints $R=1$, and since $|v|\leq1$ the average $P$ differs from the value of $p$ at $\ell$ by at most $\E|G|$. Integrating and minimising over $Y$ gives $p(b,X)\leq m_T+C+C\nu^2T$.

\subsection*{The lower bound: set-up}
Let $\theta\in(0,1]$ be a small absolute constant, to be fixed below. For $a\leq s\leq b$ put
\begin{gather*}
 r=\theta^{-1}+b-s,\qquad k=\frac1r,\qquad l=\frac{x-X}r,\\
 g=p+\frac{(x-X)^2}{2r},\qquad z=g_x=v+l,\qquad\rho=e^{-\theta g}.
\end{gather*}
All integrals in this part are over $x\in\R$. Define
\[
 Z=\int\rho,\quad H=\frac12\int\rho z^2,\quad Y_0=\frac HZ,\quad B_j=\int\rho|z|^j,\quad D=\int\rho z_{xx}^2 .
\]
The quantity $-\theta^{-1}\log Z(s)$ is a smoothed version of the infimum of $g(s,\cdot)$. At $s=a$ it is close to $m_T$, and at $s=b$ it is close to $p(b,X)$, so we have to bound the growth of $\log Z$.

We first record that, with absolute constants independent of $\theta$,
\begin{equation}\label{moments}
 B_j\leq C_jZ\quad(j=2,4,6),\qquad B_6\leq CB_4+Ce^{-c\theta r}Z .
\end{equation}
In the variable $l$ we have $g-p(s,X)\geq r(\frac12l^2-|l|)$ because $|v|\leq1$, and this is at least $\frac14rl^2$ for $|l|\geq4$. On the other hand, $g-p(s,X)\leq r(|l|+\frac12l^2)$, so $\int e^{-\theta(g-p(s,X))}\dd l\geq c/(\theta r)$ by integrating over $|l|\leq1/(\theta r)$. Here $\theta r\geq1$. Thus the region $|l|\geq4$ contributes at most $C_je^{-c\theta r}Z$ to $\int\rho(1+|l|)^j$. For $|l|\leq4$ we have $|z|\leq5$. This gives \eqref{moments}.

Put $\cD=\partial_s-l\partial_x$. From \eqref{p},
\begin{equation}\label{D}
 \cD g=-\tfrac12z^2-z_{xxx}-\nu(z_x-k)-f,\qquad\cD z=kz-zz_x-z_{xxxx}-\nu z_{xx}-f_x .
\end{equation}
For the functions $F$ that occur below,
\[
 \frac d{ds}\int F\dd x=\int(\cD F-kF)\dd x,
\]
where the integrations by parts and the differentiation under the integral are justified by the Gaussian decay of $\rho$, since $v$ and its derivatives are bounded. We also use $\rho_x=-\theta z\rho$ repeatedly.

\subsection*{The lower bound: the mass}
The first formula in \eqref{D} gives
\begin{equation}\label{mass}
 Z'=-(1+\theta\nu)kZ+\bigl(\tfrac12\theta+\nu\theta^2\bigr)B_2+\theta^2\int\rho zz_{xx}+\theta\int\rho f .
\end{equation}
In \eqref{mass} we have $\theta^2|\int\rho zz_{xx}|\leq\frac14\theta B_2+C\theta^3D$ and $f\geq0$, so
\begin{equation}\label{massbounds}
 -CkZ-C\theta^3D\leq Z'\leq CH+CD+Ce^{-cs}Z .
\end{equation}

\subsection*{The lower bound: the energy}
For $H$ we claim that
\begin{equation}\label{energy}
 H'=kH-\tfrac1{12}\theta B_4+I_4+\nu I_2+\int\rho\bigl(\tfrac12\theta z^2f-zf_x\bigr),
\end{equation}
where
\begin{align*}
 I_4&=\int\rho\bigl(-zz_{xxxx}+\tfrac12\theta z^2z_{xxx}\bigr)
  =-D+2\theta\int\rho zz_xz_{xx}-\tfrac12\theta^2\int\rho z^3z_{xx},\\
 I_2&=\int\rho\bigl(-zz_{xx}+\tfrac12\theta z^2(z_x-k)\bigr)
  =\int\rho z_x^2-\tfrac16\theta^2B_4-\tfrac12\theta kB_2 .
\end{align*}
The terms without derivatives of order two or more are $\frac14\theta B_4-\int\rho z^2z_x$, and $\int\rho z^2z_x=\frac13\theta B_4$, which gives $-\frac1{12}\theta B_4$. For $I_4$, use
\[
 (\rho z)_{xx}=\rho(z_{xx}-3\theta zz_x+\theta^2z^3),\qquad(\rho z^2)_x=\rho(2zz_x-\theta z^3).
\]
For $I_2$, use $\int\rho zz_{xx}=-\int\rho z_x^2+\frac13\theta^2B_4$.

To control the mixed terms, note that integrating by parts twice gives
\begin{equation}\label{mixed}
 \int\rho z^2z_x^2=-\frac13\int\rho z^3z_{xx}+\frac{\theta^2}{15}B_6 .
\end{equation}
Young's inequality gives first $I_4\leq-\frac34D+C\theta^2\int\rho z^2z_x^2+C\theta^4B_6$, and then, by \eqref{mixed}, $I_4\leq-\frac12D+C\theta^4B_6$. In the same way,
\[
 \nu I_2\leq\nu\int\rho z_x^2=-\nu\int\rho zz_{xx}+\tfrac13\nu\theta^2B_4\leq\tfrac18D+C\nu^2H+\tfrac13\nu\theta^2B_4 .
\]
The force contributes at most $Ce^{-cs}(B_2+Z)\leq Ce^{-cs}Z$. We insert these bounds in \eqref{energy} and replace $B_6$ by \eqref{moments}. If $\theta$ is small enough, the terms $C\theta^4B_4$ and $\frac13\nu\theta^2B_4$ are absorbed by $\frac1{12}\theta B_4$, and
\[
 H'\leq(k+C\nu^2)H-c\theta B_4-\tfrac38D+C(e^{-c\theta r}+e^{-cs})Z .
\]

\subsection*{The lower bound: conclusion}
We have $Y_0'=H'/Z-Y_0Z'/Z$. By \eqref{massbounds} the last term is at most $CkY_0+C\theta^3Y_0D/Z$, and $Y_0\leq C$ by \eqref{moments}, so for small $\theta$ the part with $D$ is absorbed. We now fix $\theta$. By the Cauchy--Schwarz inequality $B_4/Z\geq4Y_0^2$. Moreover $e^{-c\theta r}\leq Ck^2$ and $e^{-cs}\leq C(1+s-a)^{-2}$. Hence
\begin{equation}\label{riccati}
 Y_0'+c_1Y_0^2+c_1\frac DZ\leq C\bigl(k^2+\nu^4+(1+s-a)^{-2}\bigr).
\end{equation}
Since $k'=k^2$, the function $K(k+\nu^2+(1+s-a)^{-1})$ is a supersolution of the scalar inequality if $K$ is a large constant, and it exceeds $Y_0$ at $s=a$. It follows that
\[
 \int_a^bY_0\dd s\leq C\bigl(\log(2+T)+\nu^2T\bigr),\qquad\int_a^b\frac DZ\dd s\leq C(1+\nu^4T),
\]
where the second bound is obtained by integrating \eqref{riccati}. By the upper bound in \eqref{massbounds},
\begin{equation}\label{growth}
 \log Z(b)-\log Z(a)\leq C\bigl(\log(2+T)+\nu^2T\bigr).
\end{equation}

It remains to look at the endpoints. Since $r(b)=\theta^{-1}$ is a constant, integrating over $|x-X|\leq1$ gives $Z(b)\geq ce^{-\theta p(b,X)}$. At $s=a$ put $r_a=r(a)=\theta^{-1}+T$. In the region $|x-X|\leq4r_a$ we have $g\geq m_{r_a}$. The rest contributes at most $Cr_ae^{-\theta p(a,X)}$, by the estimate that led to \eqref{moments}, and $p(a,X)\geq m_{r_a}$. Hence $Z(a)\leq Cr_ae^{-\theta m_{r_a}}$. With \eqref{growth},
\[
 p(b,X)\geq m_{r_a}-C\log(2+T)-C\nu^2T .
\]
Finally, $m_T\leq m_{r_a}+\theta^{-1}$. To see this, let $Y$ be a minimising point for $m_{r_a}$, so that $|Y-X|\leq r_a$, and use $Y'=X+(T/r_a)(Y-X)$ as a competitor for $m_T$. The quadratic cost does not increase, because $|Y'-X|^2/2T=(T/r_a)|Y-X|^2/2r_a$, and $p(a,\cdot)$ changes by at most $|Y-Y'|\leq(1-T/r_a)r_a=\theta^{-1}$. This completes the proof of Proposition~\ref{comp}.\qed

\section{Oscillations of the primitive and the ancient limit}\label{limit}
The Hopf--Lax formula gives a one-sided bound for second differences, and we transfer it to $p$.

\begin{lemma}\label{second}
For $1\leq R\leq N^2$, $0\leq t\leq t_*$ and $x\in\R$,
\[
 p(t,x+R)+p(t,x-R)-2p(t,x)\leq A(R),
\]
where $A(R)=C\bigl(\log(2+R)+\nu R+\epsilon\sqrt R+\epsilon^{4/3}R^{2/3}\bigr)$.
\end{lemma}
\begin{proof}
Put $T=\min(R^2,R/\nu)$, so that $R^2/T\leq1+\nu R$, $\nu^2T\leq\nu R$ and $\log(2+T)\leq2\log(2+R)$.

If $t\geq T$, apply \eqref{HL} on $[t-T,t]$. Let $Y$ be a minimising point for $x$, and use it as a competitor for $x\pm R$. The second difference of $m_T$ is then at most $\bigl((Y-x-R)^2+(Y-x+R)^2-2(Y-x)^2\bigr)/2T=R^2/T$, and the claim follows.

If $0<t<T$, apply \eqref{HL} on $[0,t]$. Since $\nm{v(0)}_2\leq C\epsilon$, the Cauchy--Schwarz inequality gives $|p(0,Y)-p(0,x)|\leq C\epsilon\sqrt{|Y-x|}$, where for $|Y-x|>N$ we first replace $Y$ by a point closer to $x$ at which $p(0,\cdot)$ has the same value. Minimising $\sigma^2/2t-C\epsilon\sqrt\sigma$ over $\sigma\geq0$, we get $m_t(0,x)\geq p(0,x)-C\epsilon^{4/3}t^{1/3}$, while $m_t(0,x\pm R)\leq p(0,x\pm R)$. Since $t\leq R^2$, the second difference of $p(t,\cdot)$ is at most $C\epsilon\sqrt R+C\epsilon^{4/3}R^{2/3}$ plus the error in \eqref{HL}. For $t=0$ the bound $C\epsilon\sqrt R$ alone is enough.
\end{proof}

Let $M(R)=\sup_x|p(t,x+R)-p(t,x)|$ and $d_R(x)=p(t,x+R)-p(t,x)$. Applying Lemma~\ref{second} at $x$ and at $x+R$ gives
\[
 2d_R(x)\leq d_{2R}(x-R)+A(R),\qquad-2d_R(x)\leq-d_{2R}(x)+A(R),
\]
so $M(R)\leq\frac12M(2R)+\frac12A(R)$. We iterate this until $2^jR\geq N^2$. Since $p$ has period $N$ and Lipschitz constant $1$, the last term is at most $2^{-j}N\leq R/N$. In the sum of $2^{-i-1}A(2^iR)$ over $i<j$, the term $\nu R$ of $A(R)$ contributes $C\nu R$ for each $i$, and there are at most $C(1+\log N)$ steps. The other terms are summable. Thus for $1\leq R\leq N^2$
\begin{equation}\label{osc}
 M(R)\leq C\Bigl(\log(2+R)+\nu R(1+\log N)+\epsilon\sqrt R+\epsilon^{4/3}R^{2/3}+\frac RN\Bigr).
\end{equation}
This is the only place where the logarithm in \eqref{cond} is used.

\subsection*{Passage to the limit}
For each member of the sequence \eqref{seq}, translate $t_*$ to $0$, put a point where $|v|=1$ at the origin, and subtract the value of $p$ there. By \eqref{p} and the bounds on $v$ and $f$, all derivatives of $p$ are bounded uniformly along the sequence, and $p$ itself is bounded on compact sets. Since $t_*\to\infty$ and $N\to\infty$, a subsequence converges on compact subsets of $(-\infty,0]\times\R$, with all derivatives. The force tends to zero because $\epsilon\to0$. Writing $p$ and $v$ for the limits, we have
\begin{equation}\label{ancient}
 p_x=v,\qquad p_t+\tfrac12v^2+v_{xxx}=0,\qquad|v|\leq1,\qquad|v(0,0)|=1 .
\end{equation}
By \eqref{seq}, every term in \eqref{osc} except the first tends to zero for fixed $R$. Together with $|v|\leq1$ for short distances, this shows that for all $t\leq0$ and $x,y\in\R$
\begin{equation}\label{space}
 |p(t,x)-p(t,y)|\leq C\log(2+|x-y|).
\end{equation}
The minimising points in \eqref{HL} lie within distance $T$ of $X$, so the minima converge as well, and \eqref{HL} holds in the limit with $\nu=0$. Using \eqref{space} at a minimising point, and $Y=X$ as a competitor, we get for $a<b\leq0$
\begin{equation}\label{time}
 |p(b,x)-p(a,x)|\leq C\log(2+b-a).
\end{equation}

\section{There is no such limit}\label{rigid}
We show that \eqref{ancient}, \eqref{space} and \eqref{time} contradict each other. Let $R\geq2$, $T=R^2$ and $J=\log(2+R)$. Unless stated otherwise, integrals in time are over $[-T,0]$. We write $\iint_{\sigma R}$ for the integral over this time interval and $|x|\leq\sigma R$. Cutoff functions at scale $R$ are smooth, take values in $[0,1]$, and have derivatives of order $j$ bounded by $C_jR^{-j}$.

\medskip\noindent\textit{Step 1: the mass.} We have
\begin{equation}\label{l2}
 \iint_{8R}v^2\leq CRJ .
\end{equation}
Integrate the equation for $p$ in \eqref{ancient} against a cutoff $\chi(x)$ that is $1$ on $[-8R,8R]$ and vanishes outside $[-16R,16R]$. The difference of $\int\chi p$ at the two endpoints in time is at most $CRJ$ by \eqref{time}. In the term with $v_{xxx}=p_{xxxx}$ move all derivatives to $\chi$ and subtract $p(t,0)$, which is allowed since $\int\chi''''=0$. By \eqref{space} this term is at most $CTR^{-3}J=CR^{-1}J$.

\medskip\noindent\textit{Step 2: a local energy inequality.} For $\sigma\in\{1,4\}$,
\begin{equation}\label{local-energy}
 \int_{|x|\leq\sigma R}v(0,x)^2\dd x+\iint_{\sigma R}^{\mathrm{half}}v_{xx}^2
 \leq C\bigl(T^{-1}+R^{-4}\bigr)\iint_{2\sigma R}v^2+\frac CR\iint_{2\sigma R}|v|^3,
\end{equation}
where ``half'' means that the integral is over the second half of the time interval. Let $\chi=\eta^4$, where $\eta$ is a cutoff that is $1$ on $[-\sigma R,\sigma R]$ and vanishes outside $[-2\sigma R,2\sigma R]$. Testing $v_t+vv_x+v_{xxxx}=0$ with $\chi v$ gives
\[
 \frac12\frac d{dt}\int\chi v^2+\int\chi v_{xx}^2=\frac13\int\chi'v^3+2\int\chi''v_x^2-\frac12\int\chi''''v^2 .
\]
Put $\psi=\sqrt\chi=\eta^2$. Then $|\chi''|\leq CR^{-2}\psi$, and
\begin{equation}\label{interp}
 \int\psi v_x^2=-\int\psi vv_{xx}+\frac12\int\psi''v^2 .
\end{equation}
By Young's inequality $2\int\chi''v_x^2\leq\frac12\int\chi v_{xx}^2+CR^{-4}\int_{|x|\leq2\sigma R}v^2$. Multiplying by a cutoff in time that rises from $0$ to $1$ during the first half of the interval, with derivative at most $C/T$, and integrating, we obtain \eqref{local-energy}. The same argument applies with $[-T,0]$ replaced by $[-T/2,0]$.

\medskip\noindent\textit{Step 3: the cubic term.} Take $\sigma=4$ in \eqref{local-energy}. Since $|v|\leq1$, the bound \eqref{l2} controls the right-hand side, and
\[
 \iint_{4R}^{\mathrm{half}}v_{xx}^2\leq CJ .
\]
From now on all integrals in time are over $[-T/2,0]$. Using \eqref{interp} with a cutoff $\psi$ that is $1$ for $|x|\leq3R$ and vanishes for $|x|\geq4R$, the Cauchy--Schwarz inequality and \eqref{l2}, we get
\[
 \iint_{3R}v_x^2\leq C(RJ)^{1/2}J^{1/2}+CR^{-2}RJ\leq CR^{1/2}J .
\]
Let $\zeta$ be a cutoff that is $1$ for $|x|\leq2R$ and vanishes for $|x|\geq3R$, and put $\tilde p=p-p(t,0)$, so that $|\tilde p|\leq CJ$ on its support. Since $v^4=v^3\tilde p_x$,
\begin{align*}
 \iint\zeta v^4&=-\iint\zeta'v^3\tilde p-3\iint\zeta v^2v_x\tilde p\\
 &\leq\frac12\iint\zeta v^4+CJ^2\iint_{3R}v_x^2+\frac{CJ}R\iint_{3R}|v|^3
 \leq\frac12\iint\zeta v^4+CR^{1/2}J^3 .
\end{align*}
Therefore, by the Cauchy--Schwarz inequality and \eqref{l2},
\[
 \iint_{2R}|v|^3\leq\Bigl(\iint_{2R}v^2\Bigr)^{1/2}\Bigl(\iint_{2R}v^4\Bigr)^{1/2}\leq CR^{3/4}J^2 .
\]

\medskip\noindent\textit{Step 4: conclusion.} Apply \eqref{local-energy} with $\sigma=1$ on $[-T/2,0]$. By \eqref{l2} and the last bound,
\[
 \int_{-R}^Rv(0,x)^2\dd x\leq CR^{-2}RJ+CR^{-1}R^{3/4}J^2=CR^{-1}J+CR^{-1/4}J^2\longrightarrow0
\]
as $R\to\infty$. Hence $v(0,\cdot)=0$, which contradicts $|v(0,0)|=1$. This proves Theorem~\ref{log}.\qed

\end{document}